\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=.98in,top=.85in,bottom=.81in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={Certifying Gibbs structure from stationary neighborhood marginals},pdfauthor={Mark Gladden - Astra 6.2 Ultra},
 pdfsubject={Probability (interacting particle systems)},
 pdfkeywords={stationary spin-flip dynamics, Gibbs measure, conditional mutual information, entropy production, quantum steady states, local marginals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}_0}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cL}{\mathcal L}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Certifying Gibbs structure from stationary neighborhood marginals}
\author{Mark Gladden - Astra 6.2 Ultra\\[.3em]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The odds of a spin given its neighbors need not be its odds given all other spins. For an ensemble stationary under strictly positive, local single-spin flips on a finite binary cube, we prove that the measured neighborhood log odds pass every elementary square test if and only if the actual law is Gibbs on the cliques of the kinetic graph. When the test passes, integrating these odds gives the actual law without observing rates or trajectories. With calibrated rate bounds, a fit residual controls conditional information about unobserved spins. On finite cubic tori with uniformly bounded finite-range interactions, it also controls relative entropy per site without a mixing assumption. A separate quantum test verifies a supplied faithful target when its generator residuals are computable on bounded patches. Under the promise of a unique stationary state for an unknown generator in a specified span, equality to the target is equivalent to inclusion of two computable kernels. For dynamics with a reset at every site, compatible patch logarithms instead suffice to identify the state without a supplied target.
\end{abstract}

\section{Which odds are measured?}

Consider four spins on a ring. The law proportional to \(2+x_1x_2x_3x_4\) is indistinguishable from four independent fair spins on every triple. Yet three fixed spins determine whether the odds of the fourth are \(3\) or \(1/3\). Even exact, overlapping, mutually consistent histograms can hide the dependence one wants to detect. Suppose instead that the ring is known to be stationary under positive single-spin flips whose rates use only the flipped spin and its two neighbors. The result below rules out this ambiguity. It does not require observing the time evolution or identifying a single rate.

Let \(G=(V,E)\) be a finite simple undirected graph, \(n=\abs V\), and \(N_i\) the open neighborhood of \(i\). Write \(B_i=\{i\}\cup N_i\) for its star and \(O_i=V\setminus B_i\). The state space is the \emph{whole} cube \(\Omega=\{-1,1\}^{V}\). Let \(x^i\) denote the state obtained by flipping \(i\), and \(x^{i,s}\) the state obtained by setting \(x_i=s\). The kinetic promise is that the measured law \(\pi\) is stationary for some continuous-time generator
\begin{equation}
  Qh(x)=\sum_{i\in V}c_i(x_i,x_{N_i})[h(x^i)-h(x)],\qquad 0<m\le c_i\le M.
  \label{eq:kin}
\end{equation}
For the exact theorem only strict positivity is required. In finite volume such rates have a minimum and maximum. Neighbors unused by a rate are allowed. Irreducibility gives full support to \(\pi\). The measurements are the separate \emph{equal-time ensemble probabilities}
\[
 p_i(s,b)=\pi(X_i=s,X_{N_i}=b),\qquad
 \ell_i(b)=\log\frac{p_i(+,b)}{p_i(-,b)}.
\]
All logarithms are natural. Define \(\Delta_i h=h(x^{i,+})-h(x^{i,-})\). We view \(\ell_i\) as a function constant in coordinates outside \(N_i\). A clique Gibbs law on \(G\) is \(\exp U/Z_U\) with \(U\) a sum of functions supported on cliques of \(G\). This convention includes fields and absorbs inverse temperature and the sign of the physical energy into \(U\).

\newpage
\begin{theorem}[Star-marginal identification]\label{thm:star}
Under the kinetic assumption \eqref{eq:kin}, the following statements are equivalent:
\begin{enumerate}
\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item\label{star:curl} \(\Delta_j\ell_i=\Delta_i\ell_j\) for each edge \(ij\) and each assignment on \((B_i\cup B_j)\setminus\{i,j\}\).
\item\label{star:potential} There exists a potential \(U\) on \(\Omega\) with \(\Delta_i U=\ell_i\) for every \(i\).
\item\label{star:law} The actual law \(\pi\) is clique Gibbs on \(G\).
\end{enumerate}
When these conditions hold, any integrating potential in (\ref{star:potential}) gives \(\pi=\exp U/Z_U\). In particular \(X_i\) is independent of \(X_{O_i}\) given \(X_{N_i}\). Condition (\ref{star:curl}) uses four log odds, each obtained from two probability entries. The two separate star tables suffice. No joint histogram on their union is required.
\end{theorem}

The implication from (\ref{star:potential}) to (\ref{star:law}) identifies the actual ensemble, not merely a law with the proposed full conditional odds. We prove it by comparing the exterior laws on the two sides of each transition. Global stationarity makes a sum of their relative entropies vanish at an integrable field. Section~\ref{sec:quant} uses the same calculation to estimate errors, and Section~\ref{sec:boxes} gives a finite-volume entropy bound by recursively cutting interfaces. A second problem, whether a given trial state can be verified without reconstructing the dynamics, has a different answer. Section~\ref{sec:kern} proves completeness of a choice of local test operators for this purpose. Section~\ref{sec:reset} explains the stronger kinetic assumptions under which quantum patch logarithms can themselves be used to identify a state.

\paragraph{Relation to earlier work.}
Finite conditional specifications and clique factorizations are classical \cite{besag}. K\"unsch's conditional distributions are given \emph{all} other spins. They already obey a square identity and enter his time-reversal characterization \cite[Eqs.~(1.3), (1.5), Thm.~2.1]{kunsch}. The issue here is whether the corresponding identity on marginal tables identifies those full conditionals. Fredes and Marckert \cite{fredes} test invariance algebraically for a proposed spatial law and a given jump rule. Directed updates preserving an Ising law need not be reversible \cite{godreche}. Jahnel and K\"oppl \cite[Thm.~2.6]{jahnel} deduce membership in an invariant Gibbs specification from zero entropy loss in infinite volume. Assuming that the fitted Gibbs law is invariant would assume a missing step here. Horowitz \cite[Eqs.~(15)--(22)]{horowitz} separates information exchange with neighbors and with the rest of a system, and Szab\'o, Tom\'e and Borsos \cite{szabo} analyze cluster contractions of discrete probability currents. Gopalakrishnan \cite[Sec.~4]{gopal} connects local jump dynamics, detailed balance and conditional correlations. The strict entropy loss below uses this familiar kind of contraction. Its role here is to turn a static consistency check on the \emph{marginal} odds into a conclusion about the prepared law, even with currents.

Figure~\ref{fig:square} shows the four measured odds in a case where the square does not close.
The two orders refer to paths in the \emph{configuration cube}, not to paths along the kinetic graph.
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/odds-square.pdf}
\caption{\textbf{A square that does not close.} In the three-site path of Section~\ref{sec:examples}, each arrow is a measured odds ratio $p_i(+,b)/p_i(-,b)$ attached to a flip from minus to plus. With $x_2=+$ the two products are $11/6$ and $2$. The endpoint's star odds $2$ pool the two rows of panel B; conditioning instead on the exterior gives $5/3$ or $11/5$. The counts in panel B are exact, unnormalized stationary weights.}\label{fig:square}
\end{figure}

\section{Integrating the odds and identifying the law}

On an oriented edge of the configuration cube assign \(\ell_i(x_{N_i})\) to a minus-to-plus flip and its negative to the reverse. The two orders of flipping \(i,j\) have the same sum exactly when their square has zero circulation. This equality is automatic for nonneighbors. Adjacent letters of different coordinates in a path can thus be interchanged without changing its integral. Consecutive flips at the same coordinate cancel. Ordering flips and reducing in pairs proves path independence from a fixed reference vertex and hence (\ref{star:curl}) implies (\ref{star:potential}). Conversely every gradient has zero square circulation.

The potential can also be found without traversing \(\Omega\). Set \(\chi_T(x)=\prod_{j\in T}x_j\), including \(\chi_\varnothing=1\). Expand each measured function as
\[
 \ell_i=\sum_{S\subseteq N_i} a_{i,S}\chi_S,\qquad
 A_i(T)=
 \begin{cases}
 a_{i,T\setminus\{i\}},& T\setminus\{i\}\subseteq N_i,\\
 0,&\text{otherwise},
 \end{cases}\quad i\in T .
\]
For \(U=\sum_T\theta_T\chi_T\), the coefficient of \(\chi_{T\setminus\{i\}}\) in \(\Delta_i U\) is \(2\theta_T\). Thus the entries \(A_i(T)\) must agree over \(i\in T\), and agreement suffices. In particular a nonclique has a forced zero entry, not an unknown coefficient. The other entries for that set must vanish as well. Integrable potentials are clique potentials, unique up to a constant. Away from compatibility, setting \(2\theta_T=(1/\abs{T})\sum_{i\in T} A_i(T)\) on nonempty cliques and setting nonclique coefficients to zero supplies one local fit. It need not minimize a uniform error norm.

\begin{proof}[Proof of identification in Theorem~\ref{thm:star}]
Fix \(i,b\) and write \(z=x_{O_i}\). Abbreviate the two conditional laws and fluxes by
\[
 u(z)=\pi(z\mid -,b),\quad v(z)=\pi(z\mid +,b),\qquad
 f=p_i(-,b)c_i(-,b),\quad g=p_i(+,b)c_i(+,b).
\]
Locality is used before any entropy inequality: the microscopic fluxes at \(z\) are \(fu(z)\) and \(gv(z)\), with \(u,v\) the \emph{unweighted} conditional laws. Put \(j=f-g\) and denote relative entropy by \(\KL(P\Vert Q)=\sum P\log(P/Q)\). Orient each unordered edge once, from minus to plus. Applying stationarity to \(\log\pi\) gives
\begin{align}
 0
 &=\sum_{i,b,z}(fu(z)-gv(z))\,[\ell_i(b)+\log(v(z)/u(z))],\notag\\
 D:=\sum_{i,b}\{f\KL(u\Vert v)+g\KL(v\Vert u)\}
 &=\sum_{i,b}j\,\ell_i(b)\ \ge 0. \label{eq:defect}
\end{align}
Applying stationarity separately to \(U\) gives \(\sum_{i,b}j\,\Delta_i U(b)=0\) for an integrating \(U\). Then \(D=0\). All weights are positive, so \(u=v\) for each \(i,b\). Every full edge log ratio of \(\pi\) is consequently \(\ell_i=\Delta_i U\). The difference \(\log\pi-U\) is constant on a connected cube. Conversely, in a clique law each full edge ratio is independent of \(z\). Summing \(\pi(+,b,z)=e^{\Delta_i U(b)}\pi(-,b,z)\) over \(z\) gives the gradient identity in (\ref{star:potential}).
\end{proof}

\paragraph{Scalar form of the equality argument.}
Let \(\nu\propto e^U\) integrate the observed odds and put \(R=\pi/\nu\). Conditional on \(x_i=s,x_{N_i}=b\), the ratio \(t=R(x^i)/R(x)\) equals \(\pi(z\mid -s,b)/\pi(z\mid s,b)\), hence has mean one. This does not assume equal joint star marginals under \(\nu\) and \(\pi\). Since \(c_i\) is constant in the context, \(\sum_{x,i}\pi(x)c_i(x)(t-1)=0\). Also \(\sum_{x,i}\pi(x)c_i(x)\log t=\E_\pi Q\log R=0\). Therefore the sum of \(\pi(x)c_i(x)(t-1-\log t)\) vanishes. Strictness at every \(t\ne1\) forces \(R\) to be constant.

\section{What imperfect compatibility controls}\label{sec:quant}

For the same orientation, define the stationary stochastic entropy production \(\sigma\) and its projected version \(E_\star\) by
\[
 \sigma=\sum_{i,b,z}(fu-gv)\log(fu/gv),\qquad
 E_\star=\sum_{i,b}(f-g)\log(f/g).
\]
Each summand in either expression is nonnegative. Expanding the logarithm gives \(\sigma-E_\star=D\) exactly, with no factor of two. These are quantities for the specified jump process. If multiple physical channels produce the same flip, their thermodynamic entropy flux cannot in general be inferred from the aggregated rate.

Let \(U\) now be any clique fit, \(\nu=e^U/Z_U\), and
\[
 \delta=\max_{i,b}\abs{\ell_i(b)-\Delta_i U(b)},\qquad
 I_i=I_\pi(X_i:X_{O_i}\mid X_{N_i}).
\]
Let \(R_i=\E_\pi\KL(\pi_i(\cdot\mid X_{-i})\Vert\nu_i(\cdot\mid X_{-i}))\), where \(-i=V\setminus\{i\}\).

\begin{proposition}\label{prop:res}
The data and kinetic bounds imply
\[
 m\sum_i I_i\le D\le nM\delta,\qquad
 \frac1n\sum_i R_i\le \eta,\quad
 \eta=\frac{M}{m}\delta+\frac{\delta^2}{8}.
\]
\end{proposition}
\begin{proof}
Given \(b\), the exterior law is a mixture of \(u\) and \(v\). By convexity of relative entropy in its second argument, the divergence of \(u\) to this mixture is at most \(\KL(u\Vert v)\), and likewise for \(v\). Weight by \(p_i(s,b)\) and use \(c_i\ge m\). For the upper estimate subtract \(\E_\pi QU=0\) from \eqref{eq:defect} and use \(\sum_b\abs j\le\sum_b(f+g)\le M\) at each site.

In the logarithm defining \(R_i\), insert the binary conditional \(\pi_i(\cdot\mid X_{N_i})\). The first part averages to \(I_i\). The second averages, conditionally on \(b\), to the divergence of two Bernoulli laws with logits \(\ell_i(b)\) and \(\Delta_iU(b)\). For logits \(a,d\) that divergence is \(A(d)-A(a)-A'(a)(d-a)\), where \(A(a)=\log(1+e^a)\). Since \(A''\le 1/4\) it is at most \((d-a)^2/8\).
\end{proof}

\paragraph{A bounded rate tail.}
Suppose instead that a rate \(q_i(s,b,z)\in[m,M]\) has oscillation at most \(\kappa\) over \(z\) for fixed \(i,s,b\). Write \(\mu_s=\pi(\cdot\mid s,b)\) and define \(f,g\) using the corresponding conditional \emph{mean} rates. One must no longer identify \(D\) with \(\sum j\ell_i\). Rather, stationarity gives
\[
 \sum_{i,b}j\ell_i=\sum_{i,b,s}p_i(s,b)
 \E_{\mu_s}\!\left[q_i(s,b,z)\log\frac{\mu_s(z)}{\mu_{-s}(z)}\right].
\]
Subtract the minimum rate in each context. The minimum contributes at least \(m\KL(\mu_s\Vert\mu_{-s})\) inside that context. The remainder contributes at least \(-\kappa/e\). To see this, write \(t=\mu_s(z)/\mu_{-s}(z)\). Where \(t<1\), the negative part of \(\mu_s(z)\log t\) is \(\mu_{-s}(z)t\log(1/t)\le\mu_{-s}(z)/e\). Summing over those \(z\) gives the bound. The left side still differs from \(\E_\pi QU\) by at most \(nM\delta\). Thus Proposition~\ref{prop:res}'s bound on \(n^{-1}\sum R_i\) holds with \(\eta=(M\delta+\kappa/e)/m+\delta^2/8\). The tail bound is an additional physical input, not a property tested by the histograms.

\paragraph{Pattern frequencies.}
For any observed set \(S\) of \(k\ge1\) sites, write \(p_S\) for its marginal. The stationary equation for the indicator of \(X_S=y\) balances total influx and outflux for that event. An adjacent pattern \(x\) contributes at least \(mp_S(x)\) to influx, and only the \(k\) flips inside \(S\) can contribute to outflux, at most \(kMp_S(y)\). Traversing at most \(k\) edges from a most likely pattern yields
\begin{equation}
 \min_y p_S(y)\ge \beta_k=2^{-k}\bigl(m/(kM)\bigr)^k. \label{eq:freq}
\end{equation}
In particular \(\abs{\ell_i}\le\log(\abs{B_i}M/m)\) by the adjacent-pattern inequality. This bounds the fitted Walsh coefficients at fixed degree and rate ratio. It also permits conservative calibration from independent draws. If at most \(H=\sum_i2^{|B_i|}\) entries are estimated from \(N\) draws, their maximum absolute error exceeds \(t\) with probability at most \(2H e^{-2Nt^2}\) by Hoeffding's inequality. If every entry has mass at least \(\beta\) and \(t\le\beta/2\), each measured log odds has error at most \(4t/\beta\). Uniform logit error can be added to the observed fit residual before using Proposition~\ref{prop:res}, even if the fit was selected from those draws. A poor fit can have positive residual even for an exact clique law. A nonzero exact square curl, in contrast, rejects that law. For estimated tables the curl must also be separated from its sampling error. The independent-draw calculation supplies no mixing rate in physical time.

\begin{proposition}[A static lower witness for dissipation]
Under exact rate locality, let \(C_{ij}=\max\abs{\Delta_j\ell_i-\Delta_i\ell_j}\) for \(ij\in E\), and assume the maximum degree \(\Delta\ge1\). Choose \(0<\beta\le1/2\) lower bounding every pattern mass on each \(B_i\cup B_j\) for these edges, for instance by \eqref{eq:freq}. With \(L_\beta=[\beta(1-\beta)\sqrt{2\beta}]^{-1}\),
\[
 \sigma\ge D\ge m\sum_i I_i
 \ge \frac{m}{8\Delta L_\beta^2}\sum_{ij\in E} C_{ij}^{\,2}.
\]
\end{proposition}
\begin{proof}
On the same union \(S=B_i\cup B_j\), the two logits conditioning on \(S\setminus\{i\}\) and \(S\setminus\{j\}\) are gradients of \(\log p_S\), so their square curl is zero. For spin \(i\) the average conditional binary divergence from its star conditional is at most \(I_i\), by the conditional information chain rule. Every conditioning pattern has probability at least \(\beta\). Pinsker's inequality hence bounds the probability difference at that pattern by \(\sqrt{I_i/(2\beta)}\). Both probabilities and their complements are at least \(\beta\), by summing pattern masses and using that conditioning-event probabilities are at most one. On that interval the logit map is \(1/[\beta(1-\beta)]\)-Lipschitz. Subtraction of the two zero-curl augmented logits gives \(C_{ij}\le 2L_\beta(\sqrt{I_i}+\sqrt{I_j})\). Square and sum over edges. The union distribution is used in the proof, not to evaluate \(C_{ij}\).
\end{proof}

\section{Specific entropy without uniform mixing}\label{sec:boxes}

A small conditional residual does not by itself imply small global total variation. If \(\nu\) has approximate tensorization constant \(C\), in the sense \(\KL(\pi\Vert\nu)\le C\sum_i R_i\) for every \(\pi\), Proposition~\ref{prop:res} immediately gives a specific entropy bound \(C\eta\). Strong spatial mixing can give much stronger uniform factorization estimates \cite{caputo}. We now give a weaker estimate that requires no such assumption.

\begin{theorem}\label{thm:box}
On a \(d\)-dimensional cubic torus of side \(L\), let \(U\) be a sum of interactions. Assume their diameters, sup norms, and number per site have bounds independent of \(L\). Let \(\nu\propto e^U\) on the full cube, let \(\pi\) be any positive law, and define \(R_i\) as in Section~\ref{sec:quant}. If \(n^{-1}\sum_i R_i\le\eta\), then for integers \(1\le l\le L\),
\[
 \frac{\KL(\pi\Vert\nu)}{n}
 \le
 \begin{cases}
 C_0\exp(C_1 l^{d-1})\eta+C_2/l,& d\ge2,\\
 C_0 l^{C_1}\eta+C_2/l,&d=1 .
 \end{cases}
\]
Constants depend only on the stated interaction and geometry bounds. For a single block occupying the entire torus there is no \(C_2/l\) charge. Optimizing gives a uniform \(O((\log(1/\eta))^{-1/(d-1)})\) modulus for \(d\ge2\), and \(O(\eta^{1/(C_1+1)})\) for \(d=1\), as \(\eta\downarrow0\).
\end{theorem}
\begin{proof}
Tile each coordinate into intervals of lengths between \(l\) and \(2l\) (one interval is allowed). Write \(\mathcal B\) for the resulting blocks. Delete terms of \(U\) that meet more than one block and let \(\nu^0=\prod_{B\in\mathcal B}\nu^0_B\) be the resulting probability law. If \(W\) is the sum of sup norms of the deleted terms then \(W\le C n/l\): every such term meets a fixed-width layer at a coordinate interface and these layers have total size \(O(n/l)\). Let \(W_B\) count deleted norms meeting \(B\). Each deleted term meets a bounded number of blocks, so \(\sum_B W_B\le C'W\). Ratios of normalized exponential weights change in log by at most the oscillation of the perturbation. Therefore
\[
 \left\|\log\frac{\nu}{\nu^0}\right\|_\infty\le 2W,\qquad
 \left\|\log\frac{\nu_{B\mid B^c}}{\nu^0_B}\right\|_\infty\le 2W_B
\]
uniformly over frozen exteriors. The entropy chain rule for product reference \(\nu^0\), followed by conditioning each block on all other blocks instead of just earlier ones, yields
\begin{equation}
 \KL(\pi\Vert\nu)
 \le\sum_{B}\E_\pi \KL(\pi_{B\mid B^c}\Vert\nu_{B\mid B^c})
       +2W+2\sum_B W_B .\label{eq:cut}
\end{equation}
Indeed reference cross-entropies for \(\nu_B^0\) are unchanged on averaging and conditional Shannon entropies can only decrease.

For a probability \(\mu\) on a box with frozen exterior, write
\[
 \Ent_\mu f=\mu[f\log f]-\mu[f]\log\mu[f],
 \qquad \Phi(u,a)=u\log(u/a)-u+a .
\]
The identities \(\Ent_\mu f=\inf_{a>0}\mu[\Phi(f,a)]\) and \(\mu[\Ent_{\mu(\cdot\mid C^c)} f]=\inf_{a=a(X_{C^c})>0}\mu[\Phi(f,a)]\) follow by minimizing pointwise, with the zero case by limits. Suppose \(a_0\le d\mu/d\mu_0\le b_0\) and that \(\mu_0\) is product over children \(C\). Comparing the nonnegative integrands on the two measures and applying product entropy tensorization gives
\begin{equation}
 \Ent_\mu f
 \le b_0\Ent_{\mu_0} f
 \le \frac{b_0}{a_0}\sum_C \mu[\Ent_{\mu(\cdot\mid C^c)} f].
 \label{eq:transfer}
\end{equation}
Product tensorization here follows from the entropy chain rule for the probability proportional to \(f\mu_0\), conditioning on all coordinates outside each child. Crucially, the conditional measures on the far right are those of \(\mu\), not the independent cut law.

For comparison, treating single sites as the children and using uniform product as \(\mu_0\) costs at most \(\exp(k\max_i\norm{\Delta_i U}_\infty)\) on a \(k\)-site box: the potential oscillation is bounded by flipping each differing spin once. Instead bisect every nonsingleton side of the box, with lengths differing by at most one. Delete just the interactions spanning distinct children, after fixing the actual exterior. Their total oscillation is at most \(C s^{d-1}\) for maximal side \(s\), by the same interface count, also on the first periodic split. Figure~\ref{fig:separator} illustrates one branch in two dimensions. The ratio \(b_0/a_0\) is at most \(\exp(C s^{d-1})\). For each conditional child on the right of \eqref{eq:transfer}, repeat with its own exterior freshly fixed. Tower conditioning identifies each averaged leaf entropy with the corresponding single-site conditional entropy of the parent law. Bounding the product of factors by the largest along a branch suffices because all terms are nonnegative. Starting at maximal side \(2l\) and repeatedly taking at most \(\lceil s/2\rceil\), the sum of \(s^{d-1}\) before the leaves is \(O(l^{d-1})\) for \(d\ge2\); in one dimension there are \(O(\log(2l))\) terms of size one.

Apply the resulting box inequality at fixed exterior to the density \(f=d\pi_{B\mid B^c}/d\nu_{B\mid B^c}\). A leaf entropy, averaged under \(\nu_{B\mid B^c}\), equals the \(\pi_{B\mid B^c}\)-average divergence for the two single-site conditionals. This follows by factoring \(f\) into its marginal density off that site and its conditional density there. Average over \(B^c\) under \(\pi\), and sum in \eqref{eq:cut}. In detail, if \(y=x_{B^c}\), each weighted leaf is \(\sum_{x_{B\setminus\{i\}}}\pi(x_{B\setminus\{i\}}\mid y)\KL(\pi_i(\cdot\mid x_{-i})\Vert\nu_i(\cdot\mid x_{-i}))\). Averaging over \(y\) gives exactly \(R_i\), with no switch to an exterior drawn from the cut measure. For \(d\ge2\) choose \(l^{d-1}\) of order \(\log(1/\eta)/(2C_1)\); for \(d=1\) balance \(l^{C_1}\eta\) with \(1/l\). If the desired side exceeds the torus, use the whole torus without deleting any initial interactions. Its branch estimate is no worse than for the desired size.
\end{proof}
These are statements about a sequence of \emph{finite} systems. A small entropy per site does not select a phase, give a bound on a mixing time, or establish an infinite-volume Gibbs specification. Nor does deletion of bonds give product children in a fixed-charge sector.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/separator.pdf}
\caption{\textbf{Why surface area enters the finite-volume estimate.} The schematic follows one branch of an $8\times8$ box in dimension two. The crossing interactions are removed for comparison at each split (heavy lines); the next step uses the actual conditional law on the shaded child. The comparison factors multiply, so their exponents add along the branch, not across all boxes at a level. The first cut between blocks in \eqref{eq:cut} is a separate term.}\label{fig:separator}
\end{figure}

\section{Classical examples and failure of the kinetic promise}\label{sec:examples}

Three small examples permit exact stationarity and curl checks. All use binary spins \(x_i=\pm1\) and the weights below before normalization. For each model, stationarity can be checked by summing \(w(x^i)c_i(x^i)-w(x)c_i(x)\) over \(i\) at each of the \(2^n\) configurations. For each unoriented configuration edge take its minus endpoint \(x\) and record \(w(x)c_i(x)/Z\) and \(w(x^i)c_i(x^i)/Z\). Summing these pairs by \((i,b)\) gives the reference projected currents. Products of the four measured odds around squares give exponentiated curls without taking numerical derivatives.

\paragraph{A positive-current Gibbs ring.}
On a four-cycle, put \(A(x)=\#\{i:x_i=x_{i-1}\}\), \(w=2^{A(x)}\), and \(c_i=1/4\) on alignment with the predecessor and \(1\) otherwise. Summing gives \(Z=82\). All full-to-star odds ratios and all exponentiated curls equal one. The largest microscopic current magnitude is \(3/82\), and \(\sigma=(24/41)\log4\) for the entire ring, while \(D=0\). Passing the test certifies the law, not detailed balance.

\paragraph{A local chain that fails the square test.}
On the path \(0\!-\!1\!-\!2\), take \(w=6+2x_0x_1+2x_1x_2+x_0x_2\), \(c_1=1\), and endpoint rates \(1\) on alignment with the center and \(3\) otherwise. Here \(Z=48\). For example, the odds at site \(0\) given \(x_1=+\) are \(2\), whereas given also \(x_2=+\) the odds are \(11/5\). The exponentiated curls take values \(11/12,1,12/11\) over all two-spin squares in a fixed orientation. The full production is \((2/3)\log3\) and \(D=(1/3)\log(12/11)>0\). The middle star sees the whole system. The failure concerns the endpoints.

\paragraph{A nonlocal reversible chain that passes.}
For the introductory four-cycle, write \(P=\prod_i x_i\) and take \(w=2+P\), \(c_i=2-P\). Each directed flux equals \(3/32\), so even detailed balance holds. Proper marginals are uniform, hence all star logits are zero, whereas full odds are \(3\) or \(1/3\). The same local context admits rates 1 and 3. For \(k\) independent copies on disjoint rings, the relative entropy to their uniform fit is \(k[(3/4)\log(3/2)+(1/4)\log(1/2)]\), even though all star odds still pass. Constrained moves, disconnected sectors and omitted physical sites also cannot silently be admitted to \eqref{eq:kin}.

\paragraph{A seven-spin check.}
For a seven-cycle, let the left, center and right bits index the rate table \((0.2,8,3,0.6,4,0.3,2,7)\) in binary order. Solving \(Q^{\mathsf T}\pi=0\) with \(\sum\pi=1\) gives the four star logits \((-0.393859,0.455806,0.455806,-1.140518)\). A least-squares fit to a constant plus the neighbor-spin sum leaves uniform residual \(0.611497\). Table~\ref{tab:ring} compares this chain with \(c_i=\exp(-0.67x_ix_{i-1})\) and with the independent rates 2 on minus and 1 on plus. Values printed as zero are below \(10^{-12}\) in absolute value. Fits use the whole stationary law only for the final reference KL and for independent verification of the flux identities, not as input to the star fit.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}\toprule
Rate rule & \(\sigma/n\) & \(E_\star/n\) & \(D/n\) & \(\sum I_i/n\) & \(\KL(\pi\Vert\nu)/n\)\\\midrule
Eight local rates & 3.660471 & 2.818386 & 0.842085 & 0.093911 & 0.051563\\
Directed Gibbs & 0.431148 & 0.431148 & 0 & 0 & 0\\
Independent & 0 & 0 & 0 & 0 & 0\\\bottomrule
\end{tabular}
\caption{Stationary flux contraction and static errors per site on seven spins.}\label{tab:ring}
\end{table}

\section{A complete local test for a specified stationary state}\label{sec:kern}

For noncommuting observables there is no general analogue of integrating the scalar star odds. We first change the task: the candidate state is given, and we ask whether the prepared state equals it. Let \(\mathcal H=\bigotimes_{i\in V}\mathcal H_i\) be finite dimensional. Suppose the actual density matrix \(\rho\) is the \emph{unique stationary density matrix} of some physical generator \(\cL=\sum_{a=1}^q t_a L_a\) in the Schr\"odinger convention. The local linear maps \(L_a\) are known, each trace annihilating and acting as identity on operator factors outside \(D_a\). They need not separately generate completely positive evolution. For example, the span can contain local Hamiltonian commutators and bilinear dissipator columns with anticommutator subtraction. We may complexify the coefficient space. Only the actual combination must be a physical generator.

For a \emph{given faithful} target \(\sigma_0\), assume each operator
\[
 F_a=L_a(\sigma_0)\sigma_0^{-1}
\]
is computable on a known bounded patch \(T_a\). This is a right residual and need not be Hermitian. Normalization of the target cancels. If \(L_a(X)=\sum_j A_jXB_j\), the residual is \(\sum_j A_j\alpha(B_j)\) with \(\alpha(B)=\sigma_0 B\sigma_0^{-1}\). Thus bounded computable modular action on these operators suffices. For one dissipative jump \(V\) the formula is \(V\alpha(V^\dagger)-[V^\dagger V+\alpha(V^\dagger V)]/2\).

\begin{theorem}[Two kernels]\label{thm:kern}
Let \(\tr=\Tr/\dim\mathcal H\), and define
\[
 K_{ba}(\rho)=\Tr[F_b^\dagger L_a(\rho)],\qquad
 R_{ba}=\tr(F_b^\dagger F_a).
\]
Under the preceding promises,
\[
 \rho=\sigma_0\quad\Longleftrightarrow\quad
 \ker K(\rho)\ \subseteq\ \ker R .
\]
The only experimental inputs needed to form \(K\) are reduced states on \(D_a\cup T_b\) for intersecting \(D_a,T_b\). No target marginal or generator coefficient is an input.
\end{theorem}
\begin{proof}
Write \(L_z=\sum_a z_aL_a\), \(F(z)=\sum_a z_a F_a\). Then \(L_z(\sigma_0)=F(z)\sigma_0\), and the normalized Gram matrix \(R\) has kernel exactly \(\{z:F(z)=0\}\). For a general measured state \(K\) need not be Hermitian. At the target the right residual gives the different, positive Gram form
\[
 K_{ba}(\sigma_0)=\Tr(F_b^\dagger F_a\sigma_0),\qquad
 z^*K(\sigma_0)z=\Tr(F(z)^\dagger F(z)\sigma_0).
\]
Faithfulness makes this a positive Gram form with the same kernel as \(R\). Conversely stationarity of the actual state gives \(K(\rho)t=0\). Inclusion implies \(F(t)=0\), so the actual generator also fixes \(\sigma_0\). Uniqueness among density matrices gives equality. No physicality is required of spurious null vectors.

To measure an entry use the trace dual \(L_a^\sharp\), characterized by \(\Tr[A L_a(X)]=\Tr[L_a^\sharp(A)X]\). When \(D_a\cap T_b=\varnothing\), trace annihilation gives \(L_a^\sharp(F_b^\dagger)=0\) because its local factor on \(D_a\) is \(L_{a,D_a}^\sharp(I)=0\). Otherwise its support is contained in the stated union, and its Hermitian real and imaginary parts are measurable there. Products in \(R\) involve only known operators and normalized trace, which factorizes on disjoint sets. No possibly remote product is measured.
\end{proof}

With bounded degree, bounded geometric radii and a bounded dictionary size per site, there are only \(O(n)\) intersecting pairs. This is a count of distinct local measurements at exact precision, not a uniform sample complexity. The theorem allows kernels of dimension greater than one. Equal ranks cannot test the direction of a subspace. Nor does one common null vector suffice: it may represent a combination other than the actual generator. A generator missing from the dictionary or a stationary state that is not unique invalidates the identification. For instance \((I+\gamma Z^{\otimes n})/2^n\) and \(I/2^n\) have identical proper reductions and are both fixed by local dephasing. Their trace distance is \(\abs{\gamma}/2\) for \(0<|\gamma|<1\).

\paragraph{Computable modular action.}
For \(\sigma_0\propto\exp(-\sum_X h_X)\) with mutually commuting finite-range \(h_X\), all factors with \(X\cap\supp B=\varnothing\) cancel in \(\alpha(B)\), after commuting them next to \(B\). Only the initial overlap neighborhood is needed. For \(\sigma_0\propto PP^\dagger\) with \(P\) a specified bounded-depth circuit of bounded-support invertible gates, conjugate through the layers of \(P^\dagger\) and \(P\). A disjoint gate cancels with its inverse at each layer. The resulting circuit cone bounds the support even when the gates are nonunitary. Neither construction says that the target is stabilizable by every dictionary. Finite modular spread does not provide a finite-range logarithm by this argument. A generic noncommuting local Hamiltonian does not provide strict finite support for imaginary-time conjugation.

\paragraph{Fixed-charge verification.}
On \(\Omega_k=\{x\in\{0,1\}^n:\sum x_i=k\}\), suppose an unknown irreducible generator belongs to a known span of local conservative moves. For a trial canonical weight \(q(x)\propto e^{U(x)}\) positive on the sector, the residual function of a column with transition weights \(\lambda_a(x,y)\) is
\[
 F_a(x)=\sum_{y\ne x}\lambda_a(y,x)e^{U(y)-U(x)}
       -\sum_{y\ne x}\lambda_a(x,y).
\]
For local templates with local rates and bounded-range \(U\), one enumerates local predecessors and terms meeting the changed sites. In the proof of Theorem~\ref{thm:kern}, replace the normalized trace by expectation under the uniform sector law and matrix multiplication of residuals by pointwise multiplication. Each pattern on \(u\) fixed sites with \(s\) ones has uniform-sector weight \(\binom{n-u}{k-s}/\binom nk\), interpreted as zero for infeasible patterns. Thus \(R\) can be computed on unions of supports without assuming their independence. The weak-stationarity entries still vanish for disjoint supports because a disjoint move leaves a test function unchanged. Linear dependencies and null vectors caused by the sector are retained. This \emph{verifies} a proposed canonical \(U\). It neither recovers one by integrating exchange odds nor asserts unconstrained conditional independence.

\paragraph{Noisy linear algebra.}
Expand all \(F_a\) in the union of \(r\) distinct words from a normalized-trace orthonormal unitary operator basis, obtaining a coefficient matrix \(B\) with \(B^\dagger B=R\). Suppose \(\norm{\widehat K-K(\rho)}_2\le\epsilon\) in spectral norm and \(\norm{t}_2\le T\) in a fixed clock convention. For every \(r\)-by-\(q\) matrix \(Y\),
\begin{equation}
 \norm{\cL(\sigma_0)}_1
 \le \sqrt{r}\,T\big(\norm{B-Y\widehat K}_2+\epsilon\norm{Y}_2\big).
 \label{eq:noisy}
\end{equation}
Indeed \(K(\rho)t=0\), so bound \(Bt=(B-Y\widehat K)t+Y(\widehat K-K(\rho))t\). The word expansion bounds \(\norm{F(t)}_\infty\) by \(\norm{Bt}_1\le\sqrt r\norm{Bt}_2\), and \(\norm{F(t)\sigma_0}_1\le\norm{F(t)}_\infty\). In the noiseless case the existence of \(Y\) with \(B=YK\) is exactly kernel inclusion. Using the exact kernel of a noisy, accidentally nonsingular matrix could instead pass a false target. Sector function bases require their own sup-norm evaluation bound.

To turn \eqref{eq:noisy} into a bound on \(\norm{\rho-\sigma_0}_1\) one needs a bound for the inverse stationarity equation on traceless Hermitian matrices, for instance \(\norm{H}_1\le C\norm{\cL H}_1\) there. Apply it to \(H=\rho-\sigma_0\). For a nonnormal generator the eigenvalues alone do not control this induced inverse norm. A separate obstruction is slow relaxation: reset two independent qubits to \(\tau\ne I/2\) and \(\omega\) at rates \(\varepsilon\) and one. The fixed state is \(\tau\otimes\omega\). At the wrong target \((I/2)\otimes\omega\), the trace norm of the generator residual is exactly \(\varepsilon\norm{\tau-I/2}_1\), while the trace distance from the fixed state is \(\norm{\tau-I/2}_1/2\) for every \(\varepsilon>0\). The difference of the two states is an eigenmode of eigenvalue \(-\varepsilon\), so the inverse bound must have \(C\ge 1/\varepsilon\). Here a relaxation rate vanishes; the example does not test nonnormality at fixed gap or exclude other static estimators.

\paragraph{Relation to stationary-state inference.}
Bairey et al.\ \cite[Eqs.~(4)--(6)]{bairey} use weak stationarity measured on local observables to infer local dynamics. Da Silva Souza and Iemini \cite[Sec.~II]{souza} use a global residual Gram criterion for a given state, while Guo et al.\ \cite{guo} exploit target modular structure to design dynamics. Here the right residuals choose a set of weak probes whose Gram is faithful at the target. The inclusion tests a \emph{different measured state} and does not require learning the generator. Thermal-state learning and certification under thermal promises \cite{berg,bluhm} answer a different question and can give quantitative guarantees not furnished by Theorem~\ref{thm:kern}.

\section{Learning from quantum patch logarithms under resets}\label{sec:reset}

There is another way to use stationary quantum measurements, but the needed kinetic hypothesis is stronger than uniqueness. Suppose \(\rho>0\) and \(\sum_a G_a\rho=0\), where each \(G_a\) \emph{separately} generates a trace-preserving completely positive semigroup on \(D_a\). Include at each site \(i\) a summand \(r_i(\mathcal R_i-\id)\), \(r_i>0\), where \(\mathcal R_i(X)=\tau_i\otimes\Tr_i X\) for a fixed single-site state \(\tau_i\) (tensor factors in their natural order). Other terms may overlap and need not fix \(\rho\). Choose a buffer \(P_a\supseteq D_a\), write \(T'_a=V\setminus P_a\), and embed \(\log\rho_{P_a}\) with identities. Use subscript \(i\) on a buffer for the reset at \(i\).

\begin{proposition}\label{prop:reset}
For any common Hermitian \(H\) let
\[
 d_a=\inf_{A=A^\dagger\ {\rm on}\ D_a^c}
       \norm{H-\log\rho_{P_a}-A}_\infty,\qquad \norm{G_a\rho}_1\le g_a .
\]
Then
\[
 \sum_i r_i I_\rho(i:T'_i\mid P_i\setminus\{i\})\le\sum_a g_a d_a .
\]
If all \(d_a=0\), these conditional mutual informations vanish and the actual state is \(\rho=e^H/\Tr e^H\).
\end{proposition}
\begin{proof}
Evolve by \(G_a\) alone. It acts inside \(P_a\), so \(I(P_a:T'_a)\) is nonincreasing by data processing. Since the exterior marginal is fixed and \(\rho\) is faithful, its initial rate of loss is
\[
 h_a=-\Tr[(G_a\rho)(\log\rho-\log\rho_{P_a})]\ \ge0 .
\]
The \(\log\rho\) pairing vanishes after summation by stationarity, as does the pairing with \(H\). Each \(G_a\rho\) pairs to zero with every operator supported off \(D_a\). Thus \(\sum_a h_a\le\sum_a g_a d_a\) by trace duality.

For a reset at \(i\), the time-\(t\) state is \(p\rho+(1-p)\mathcal R_i\rho\) with \(p=e^{-r_i t}\). The two endpoints have the same \(T'_i\)-marginal. Mutual information, viewed as relative entropy to the product of marginals, is convex along this mixture because that reference product is affine when the exterior marginal is fixed. At the reset endpoint it equals \(I_\rho(P_i\setminus\{i\}:T'_i)\), since the new spin is independent. Using \(1-p=r_it+o(t)\) gives \(h_i\ge r_i I_\rho(i:T'_i\mid P_i\setminus\{i\})\). This proves the bound.

At zero residual each reset conditional information is zero. The equality structure for strong subadditivity \cite[Thm.~6]{hayden} gives, for a faithful state,
\[
 \log\rho-\log\rho_{P_i}
   =\log\rho_{-i}-\log\rho_{P_i\setminus\{i\}},
\]
an operator off \(i\). Exact fit means \(H-\log\rho_{P_i}\) is also off \(i\) (the subspace is closed). Hence \(\log\rho-H\) acts off every tensor factor and is scalar. Normalize.
\end{proof}
For an exact fit, expand the patch logarithms in a tensor-product operator basis containing identity at each site and traceless remaining basis elements. Every word meeting \(D_a\) must have the coefficient specified by that logarithm, zero if the word extends outside \(P_a\). Every nonidentity word meets a reset site. Checking these prescriptions gives the common \(H\) up to its scalar, if it exists, using the union of observed patch words. For approximate fits the norm of the difference with all terms off \(D_a\) removed is an admissible upper bound for \(d_a\). Patch logarithms can be ill-conditioned at small eigenvalues. This is not a converse for arbitrary noncommuting Gibbs states, and small conditional information in this bound is not a global trace-distance certificate.

\section{Finite tests of the two quantum criteria}

For the inclusion test, measure leakage as the spectral norm of the map \(z\mapsto F(z)\) restricted to the numerical kernel of \(K\), with Euclidean coefficient norm and normalized Hilbert--Schmidt output norm. A relative singular-value threshold \(10^{-9}\) is used. Thus leakage can distinguish two kernels of the same dimension. The following finite enumerations generate exact-model marginals numerically. They are checks on the formulae rather than precision guarantees.

\paragraph{Driven dimers.}
Use eight qubits, grouped into four disjoint pairs. On each logical qubit choose the two \(X\)-basis raising and lowering channels with coefficients \(1.30,0.06\), and the Hamiltonian column \(Z/2\) with coefficient \(0.27\). Conjugate all these terms by controlled-\(Z\) on each pair. The tensor product of the faithful one-qubit steady states is thereby mapped to the tensor product of four driven dimer states. The two positive transition rates in the \(X\) basis damp all traceless Bloch components: with rate sum \(s\) their dissipative decay rates are \(s,s/2,s/2\). The Hamiltonian adds a skew-symmetric rotation, so every nonstationary mode decays. Both jumps would have to preserve the range of a rank-one fixed state, but the raising and lowering matrices have no common invariant line. Thus the fixed qubit is faithful. Tensoring the relaxing semigroups and conjugating gives uniqueness for the full model. Single-dimer negativity is \(0.411383\), and the unscaled single-qubit Hamiltonian column alone gives trace-norm residual \(0.909328\). Enlarge the 24 true columns by eight single-site \(X\) Hamiltonian columns and seven nearest-neighbor \(X\otimes Y\) dissipator columns. These 15 additions have zero actual coefficient and are included in both tests. The good data are generated by the target. For the negative control, keep the same target and change just the first logical qubit's three coefficients to \(0.48,0.83,-0.19\) when generating the data. Patches have size at most five. In both cases the \(39\)-column measured matrix has rank 31. Good and bad kernel leakages are respectively \(6.4\times10^{-12}\) and \(11.54\), although the actual generator coefficients satisfy the weak equations to within \(3\times10^{-11}\) in each case. In the mismatched case the true generator itself witnesses noninclusion: its target residual has normalized Hilbert--Schmidt norm \(\norm{F(t)}_{2,0}=11.28\), with \(\norm{A}_{2,0}^2=\tr(A^\dagger A)\). Meanwhile the generator on any unchanged dimer still fixes both states, so a common nonzero null vector also survives.

\paragraph{Canonical sector.}
On the ten-site ring with four particles, take asymmetric exclusion at rates \(1.9,0.3\) for the two oriented hops. The uniform sector law is stationary because each cyclic pattern has as many \(10\) as \(01\) boundaries. It is unique by irreducibility. Give each bond and direction an independent column, twenty in all. Testing the uniform target gives rank 9, nullity 11 and leakage \(2.3\times10^{-15}\). The same observed law tested against \(q(x)\propto\exp(0.37\sum_i x_i x_{i+1})\), now with \(x_i\in\{0,1\}\), gives rank 9 and nullity 11 \emph{again}, but leakage \(0.21727\). The current per bond is \((1.9-0.3)4(10-4)/(10\cdot9)=0.42667\). Figure~\ref{fig:leak} compares the two tests. Neither identifies a unique set of clocks.
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/kernel-leakage.pdf}
\caption{\textbf{Equal ranks do not certify a target.} Each row compares two numerical kernels in the same finite dictionary. The circle and diamond locate the norm of $F$ on the measured kernel for matched and mismatched state--target pairs. In the dimers, the measured state changes at fixed target; in the ring, the target changes at fixed measured law. The small positive values reflect floating-point arithmetic, not an analytical tolerance or a trace-distance guarantee.}\label{fig:leak}
\end{figure}

\paragraph{Modular spread and a long word.}
On an open eight-qubit chain take the normalized product
\[
 \sigma_0\propto
 e^{(a/2)\sum_{j=0}^{6}Z_j Z_{j+1}}\,
 e^{b\sum_{j=0}^{7}X_j}\,
 e^{(a/2)\sum_{j=0}^{6}Z_j Z_{j+1}},\qquad a=0.29,\ b=0.33 .
\]
Layer cancellation is exact. Numerically \([\alpha(Z_0),Z_4]\) has normalized Hilbert--Schmidt norm \(1.1\times10^{-15}\) while \([\alpha(Z_0),X_1]\) has norm \(0.417\). The normalized-trace coefficient of \(Z_0 X_1\cdots X_6 Z_7\) in \(\log\sigma_0\) is approximately \(-4.15\times10^{-9}\). This finite observation illustrates the distinction between modular support and support of a logarithm. No stabilizing generator or asymptotic nonlocality is established for this example.

\paragraph{Buffered information.}
In a four-qubit periodic chain take Hamiltonian \(\sum_i(Z_i Z_{i+1}+0.67X_i)\) and reset each spin at rate \(0.72\) to \((I+0.60Z)/2\). Solving the normalized stationary linear system gives minimum eigenvalue \(0.00808\). Use the three-site star for each reset. In Proposition~\ref{prop:reset} the measured weighted conditional information sum is \(0.032614\), against \(\sum h_a=0.062352\). At \(H=0\) the conservative upper estimate is \(3.79899\), using \(\norm{G_i\rho}_1\le 2r_i\) and taking the off-site part from the normalized partial trace of each patch logarithm. At this choice of fit, Hamiltonian terms pair to zero with the fit and with their respective buffer logarithms: each commutator generates unitary motion on its buffer and hence preserves that marginal entropy. The displayed upper estimate keeps this exact zero instead of charging a norm bound. It does not omit Hamiltonian terms from the dynamics or from the general proposition. The gap between the numbers illustrates the potential looseness of the computable upper estimate.

\section{Scope}

The classical square test concerns the actual stationary law on the specified finite graph. Failing the test rules out that graph's clique law, not every longer-range model. Passing it relies on the physical locality and positivity of the flips and says nothing about reversibility. The quantitative bound still needs calibrated kinetic bounds. For quantum systems, unique stationarity suffices to verify a \emph{supplied} candidate when its right residuals are local. It does not justify reading a Gibbs potential from arbitrary quantum reductions. The patch-log conclusion uses explicit reset channels for precisely this reason. Neither quantum statement supplies a dimension-free finite-precision global state estimate.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}